\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Subdominant eigenvalues and scrambling products of stochastic matrices with given column sums}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\cS}{\mathcal S}
\newcommand{\file}[1]{\texttt{#1}}

\title[Stochastic matrices with given column sums]{Subdominant eigenvalues and scrambling products of stochastic matrices with given column sums}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{15B51, 15A18, 15A42, 60J10}
\keywords{stochastic matrix, column sums, subdominant eigenvalue, scrambling matrix, Sarymsakov matrix, coefficient of ergodicity}

\begin{document}

\begin{abstract}
Let $\mathcal S(c)$ be the set of the $n\times n$ row stochastic matrices whose column sums are the entries
$c_1\ge\dots\ge c_n$ of a given vector $c$, and let $\lambda_2(c)$ be the largest modulus of a subdominant eigenvalue
of a matrix in $\mathcal S(c)$. In 2009 Kirkland found the three cases in which $\lambda_2(c)<1$ and posed four
problems. We solve two of them, and the other two in one of the two cases that they are about. If $1<c_1<2$ and
$c_j<1$ for $j\ge2$, then every product of $n-1$ matrices from $\mathcal S(c)$ is scrambling: any two of its rows have
positive entries in a common column. The number $n-1$ is the smallest possible. Kirkland had proved this for
$n^2-3n+3$ factors. The matrices belong to a class studied by Sarymsakov, for which this bound is classical. If
$c_1>n-1$, we determine all matrices in $\mathcal S(c)$ whose subdominant eigenvalue has the largest possible modulus
$n-c_1$. In general there is exactly one. If $c_1<n-1$ and $c_2+\dots+c_{n-1}<1$, we show that a lower bound of
Kirkland for $\lambda_2(c)$ is the exact value. It is attained at an extreme point of $\mathcal S(c)$. In the case
$1<c_1<2$ this remains open for $n\ge4$, and we show that $1-\lambda_2(c)$ can be exponentially small there.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Subdominant eigenvalues and column sums}

A square matrix $A=(a_{ij})$ with nonnegative entries is \emph{stochastic} if all its row sums are $1$. Then $1$ is an
eigenvalue of $A$, and no eigenvalue has a larger modulus. We order the $n$ eigenvalues such that
$1=|\lambda_1(A)|\ge|\lambda_2(A)|\ge\dots\ge|\lambda_n(A)|$. If $|\lambda_2(A)|<1$, then the Markov chain with the
transition matrix $A$ converges to a unique stationary distribution, and $|\lambda_2(A)|$ is the asymptotic rate of
convergence.

Kirkland \cite{Kirkland} asked what the column sums of $A$ tell about $|\lambda_2(A)|$. Let $c=(c_1,\dots,c_n)$ be a
vector with $c_1\ge c_2\ge\dots\ge c_n\ge0$ and $c_1+\dots+c_n=n$, where $n\ge3$. Let $\cS(c)$ be the set of the
stochastic $n\times n$ matrices whose $j$th column has the sum $c_j$ for all $j$. This is a convex polytope, and it is
not empty. Let
\[
  \lambda_2(c)=\max\{|\lambda_2(A)|:\ A\in\cS(c)\}.
\]
A stochastic matrix is \emph{scrambling} if for any two of its rows there is a column in which both have a positive
entry. With the coefficient of ergodicity
\begin{equation}\label{eq:tau}
  \tau(A)=1-\min_{i,j}\sum_{k=1}^n\min\{a_{ik},a_{jk}\}
\end{equation}
this means that $\tau(A)<1$. It is known that $|\lambda_2(A)|\le\tau(A)$, see \cite[Proposition 1.1]{Kirkland}.
Kirkland proved that $\lambda_2(c)<1$ holds exactly for three kinds of vectors \cite[Sections 2 to 4]{Kirkland}:
\begin{itemize}
\item[(0)] $c_1>n-1$; in this case $\lambda_2(c)=n-c_1$;
\item[(i)] $c_1<n-1$ and $c_2+\dots+c_{n-1}<1$;
\item[(ii)] $1<c_1<2$ and $c_j<1$ for $j=2,\dots,n$.
\end{itemize}
For $n=3$ the cases (i) and (ii) are the same. For $n\ge4$ they exclude each other, because then
$c_1>n-\frac32\ge\frac52$ in case (i). For the cases (i) and (ii) the paper \cite{Kirkland} contains upper and lower
bounds for $\lambda_2(c)$.

\subsection{Four problems}

Section 5 of \cite{Kirkland} contains four problems. Here is their content in our words.
\begin{itemize}
\item[] \emph{Problem 1.} Let $c_1>n-1$. Characterize the matrices $A\in\cS(c)$ with
$|\lambda_2(A)|=\lambda_2(c)=n-c_1$.
\item[] \emph{Problem 2.} Improve the upper bounds for $\lambda_2(c)$ in the cases (i) and (ii).
\item[] \emph{Problem 3.} Is it true in the cases (i) and (ii) that $|\lambda_2(A)|=\lambda_2(c)$ for some extreme
point $A$ of $\cS(c)$?
\item[] \emph{Problem 4.} In case (ii), any product of $n^2-3n+3$ matrices from $\cS(c)$ is scrambling. For each
$n\ge3$ \textquotedblleft find the minimum $k$ such that the product of any $k$ matrices in
$\cS(c)$\textquotedblright{} is scrambling.
\end{itemize}
It is noted there that $k\ge n-1$ in Problem 4, and that a solution leads to a better bound in case (ii).

\subsection{Results}

\begin{theorem}[Problem 4]\label{thm:scrambling}
Let $n\ge3$, $1<c_1<2$ and $c_j<1$ for $j=2,\dots,n$. Then every product of $n-1$ matrices from $\cS(c)$ is
scrambling, and for every such $c$ there is a matrix $A\in\cS(c)$ such that $A^{n-2}$ is not scrambling. So the
minimum in Problem 4 is $n-1$.
\end{theorem}

\begin{corollary}[Problem 2, case (ii)]\label{cor:bound}
In case (ii) let $\gamma=\min\{2-c_1,1-c_2\}$. Then $\lambda_2(c)\le\bigl(1-\gamma^{n-1}\bigr)^{1/(n-1)}$.
\end{corollary}

This is Theorem 4.5 of \cite{Kirkland} with $n-1$ in place of $n^2-3n+3$. Since $k\mapsto(1-\gamma^k)^{1/k}$ is
increasing for $0<\gamma<1$, the bound is smaller.

\begin{theorem}[Problem 1]\label{thm:extremal}
Let $c_1>n-1$ and $s=n-c_1=c_2+\dots+c_n$. If $s=0$, then $\cS(c)$ has only one element. Let $s>0$. The matrices
$A\in\cS(c)$ with $|\lambda_2(A)|=s$ are the following.
\begin{enumerate}
\item[(a)] The matrix with the first row $(1-s,c_2,\dots,c_n)$ in which all other rows are $(1,0,\dots,0)$. Here
$\lambda_2(A)=-s$.
\item[(b)] If $c_3=0$, also the matrix with the second row $(1-s,s,0,\dots,0)$ in which all other rows are
$(1,0,\dots,0)$. Here $\lambda_2(A)=s$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Problems 2 and 3, case (i)]\label{thm:exact}
Let $n\ge3$, $c_1<n-1$ and $c_2+\dots+c_{n-1}<1$. Then
\begin{equation}\label{eq:exact}
  \lambda_2(c)=\frac12\Bigl(c_1-n+2+\sqrt{(c_1-n+2)^2+4(c_2+\dots+c_{n-1})(n-1-c_1)}\Bigr),
\end{equation}
and the maximum is attained at an extreme point of $\cS(c)$, namely at the matrix
\begin{equation}\label{eq:A0}
  A_0=\begin{pmatrix}0&c_2&\cdots&c_{n-1}&1-c_2-\dots-c_{n-1}\\1&0&\cdots&0&0\\
  \vdots&\vdots&&\vdots&\vdots\\1&0&\cdots&0&0\\c_1-n+2&0&\cdots&0&n-1-c_1\end{pmatrix}.
\end{equation}
\end{theorem}

This matrix is in \cite[Example 3.7]{Kirkland}, where it gives the lower bound in \eqref{eq:exact}. The new part is
the upper bound.

As an example let $c=(\frac32,\frac34,\frac34)$. This is the vector at the beginning of \cite{Kirkland}. Every product
of two matrices from $\cS(c)$ is scrambling, and $A_0$ is not. By Theorem~\ref{thm:exact} we have
$\lambda_2(c)=\frac14(1+\sqrt7)=0.9114\dots$. For comparison, Corollary~\ref{cor:bound} gives
$\lambda_2(c)\le(1-\frac1{16})^{1/2}=0.9682\dots$, with the exponent $n^2-3n+3=3$ one gets
$(1-\frac1{64})^{1/3}=0.9947\dots$, and the bound for $n=3$ in \cite[Remark 3.6]{Kirkland} is
$\sqrt{7/8}=0.9354\dots$.

We prove the theorems in Sections~\ref{sec:products}, \ref{sec:first} and~\ref{sec:exact}. Section~\ref{sec:open} is
about what remains open, and Section~\ref{sec:programs} describes two programs that test the statements.

\section{Products of matrices}\label{sec:products}

For a nonempty set $R$ of rows of a stochastic matrix $A$ let $N_A(R)$ be the set of the columns in which at least one
row of $R$ has a positive entry.

\begin{lemma}\label{lem:count}
Let $1<c_1<2$ and $c_j<1$ for $j\ge2$, let $A\in\cS(c)$, and let $R$ be a nonempty set of rows. If $1\notin N_A(R)$,
then $|N_A(R)|\ge|R|+1$. If $1\in N_A(R)$, then $|N_A(R)|\ge|R|$.
\end{lemma}

\begin{proof}
All positive entries of the rows in $R$ are in the columns of $N=N_A(R)$. Hence
\[
  |R|=\sum_{i\in R}\sum_{j\in N}a_{ij}\le\sum_{j\in N}c_j .
\]
If $1\notin N$, then the right side is less than $|N|$. If $1\in N$, it is less than $2+(|N|-1)=|N|+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scrambling}]
Let $A_1,\dots,A_m\in\cS(c)$, and suppose that $A_1A_2\cdots A_m$ is not scrambling. So there are two rows $p$ and $q$
of the product that have no common column with positive entries. Let $X_0=\{p\}$, $Y_0=\{q\}$, and
$X_t=N_{A_t}(X_{t-1})$, $Y_t=N_{A_t}(Y_{t-1})$ for $t=1,\dots,m$. Then $X_t$ and $Y_t$ are the sets of the positive
positions in the rows $p$ and $q$ of $A_1\cdots A_t$. The sets $X_m$ and $Y_m$ are disjoint. Therefore $X_t$ and $Y_t$
are disjoint for all $t$, because every row of the matrices $A_{t+1},\dots,A_m$ has a positive entry, so that a common
element of $X_t$ and $Y_t$ would lead to a common element of $X_m$ and $Y_m$. In particular, for each $t\ge1$ column
$1$ is missing in $X_t$ or in $Y_t$, and Lemma~\ref{lem:count} gives
\[
  |X_t|+|Y_t|\ge|X_{t-1}|+|Y_{t-1}|+1 .
\]
It follows that $n\ge|X_m|+|Y_m|\ge m+2$, that is $m\le n-2$. So every product of $n-1$ matrices from $\cS(c)$ is
scrambling.

The following matrix is taken from \cite[Section 5]{Kirkland}. For $1\le k\le n-1$ let $d_k=c_1+\dots+c_k-k$. Since
the sum of all $c_j$ is $n$, we have $d_k=\sum_{j>k}(1-c_j)$. Hence $1>c_1-1=d_1>d_2>\dots>d_{n-1}>0$. Let $A$ be the
matrix with
\[
  a_{11}=1,\qquad a_{k,k-1}=d_{k-1},\quad a_{kk}=1-d_{k-1}\quad(k=2,\dots,n)
\]
and all other entries $0$. It is stochastic. The sum of its first column is $1+d_1=c_1$, that of column $k$ is
$1-d_{k-1}+d_k=c_k$ for $2\le k\le n-1$, and that of the last column is $1-d_{n-1}=c_n$. So $A\in\cS(c)$. The first
row of $A^{n-2}$ is $(1,0,\dots,0)$, and the entry of $A^{n-2}$ in the position $(n,1)$ is $0$, because one step goes
from an index $k$ to $k$ or $k-1$ only. So $A^{n-2}$ is not scrambling.
\end{proof}

For example, for $n=4$ and $c=(\frac32,\frac56,\frac56,\frac56)$ this matrix and its square are
\[
  A=\begin{pmatrix}1&0&0&0\\\frac12&\frac12&0&0\\0&\frac13&\frac23&0\\0&0&\frac16&\frac56\end{pmatrix},\qquad
  A^2=\begin{pmatrix}1&0&0&0\\\frac34&\frac14&0&0\\\frac16&\frac7{18}&\frac49&0\\
  0&\frac1{18}&\frac14&\frac{25}{36}\end{pmatrix}.
\]
The first and the last row of $A^2$ have no common column with positive entries. In $A^3$ all entries of the first
column are positive.

\subsection*{Relation to Sarymsakov matrices}
A stochastic matrix $A$ is called a \emph{Sarymsakov matrix} if for any two disjoint nonempty sets $R,R'$ of rows
either $N_A(R)\cap N_A(R')\ne\varnothing$ or $|N_A(R)\cup N_A(R')|>|R\cup R'|$. The class goes back to
\cite{Sarymsakov}. It is a classical fact that every product of $n-1$ Sarymsakov matrices of order $n$ is scrambling,
see \cite{Seneta} and \cite{Xia}. The first part of the proof above is the usual argument for this. What is needed for
Problem 4 is the observation that all matrices of $\cS(c)$ are Sarymsakov matrices in case (ii), which follows from
Lemma~\ref{lem:count}.

\subsection*{All column sum vectors}
For any $c$ let $k(c)$ be the smallest number $k$ such that all products of $k$ matrices from $\cS(c)$ are scrambling,
and $k(c)=\infty$ if there is no such number. Together with the results of \cite{Kirkland},
Theorem~\ref{thm:scrambling} gives
\[
  k(c)=1,\qquad k(c)=2,\qquad k(c)=n-1
\]
in the cases (0), (i) and (ii), and $k(c)=\infty$ for all other $c$. Indeed, in case (0) all matrices in $\cS(c)$ are
scrambling, for $c_1<n-1$ some are not \cite[Proposition 2.1]{Kirkland}, and in case (i) the product of any two is
scrambling \cite[Theorem 3.8 and Remark 3.9]{Kirkland}. For all other vectors there is a matrix $A\in\cS(c)$ with
$|\lambda_2(A)|=1$, and since $1=|\lambda_2(A)|^k=|\lambda_2(A^k)|\le\tau(A^k)$, no power of $A$ is scrambling.

\begin{proof}[Proof of Corollary~\ref{cor:bound}]
We follow \cite[Section 4]{Kirkland}. By \cite[Lemma 4.2]{Kirkland} all positive entries of the extreme points of
$\cS(c)$ are at least $\gamma$. Let $A\in\cS(c)$. Then $A$ is a convex combination of extreme points, and $A^{n-1}$ is
a convex combination of products of $n-1$ extreme points. Let $B$ be such a product. All its positive entries are at
least $\gamma^{n-1}$, and $B$ is scrambling by Theorem~\ref{thm:scrambling}. So $\tau(B)\le1-\gamma^{n-1}$ by
\eqref{eq:tau}. The function $\tau$ is convex, because $\tau(B)$ is the maximum of $\frac12\sum_k|b_{ik}-b_{jk}|$ over
all pairs $i,j$. Hence $|\lambda_2(A)|^{n-1}=|\lambda_2(A^{n-1})|\le\tau(A^{n-1})\le1-\gamma^{n-1}$.
\end{proof}

\section{A large first column sum}\label{sec:first}

We use left eigenvectors, here and in the next section. For a matrix $A\in\cS(c)$ let
$r_i=1-a_{i1}=\sum_{k\ge2}a_{ik}$. Then $0\le r_i\le1$ and
\begin{equation}\label{eq:r}
  r_1+\dots+r_n=c_2+\dots+c_n=n-c_1=s .
\end{equation}
Let $\lambda\ne1$ be an eigenvalue of $A$, and let $y=(y_1,\dots,y_n)\ne0$ be a row vector with $yA=\lambda y$. If we
multiply this equation by the column vector with all entries $1$, we get $\sum_iy_i=\lambda\sum_iy_i$. So
\begin{equation}\label{eq:sum}
  y_1+y_2+\dots+y_n=0 .
\end{equation}
If the eigenvalue $1$ is not simple, it has a left eigenvector with \eqref{eq:sum}, too, because the eigenvalue $1$ of
a stochastic matrix has as many independent eigenvectors as its multiplicity. This shows: if there is a number $t<1$
such that $|\lambda|\le t$ for every eigenvalue $\lambda$ that has a left eigenvector with \eqref{eq:sum}, then $1$ is
a simple eigenvalue and $|\lambda_2(A)|\le t$.

\begin{proof}[Proof of Theorem~\ref{thm:extremal}]
If $s=0$, then $c=(n,0,\dots,0)$, and all rows of a matrix in $\cS(c)$ are $(1,0,\dots,0)$. Let $0<s<1$ and
$A\in\cS(c)$, and let $\lambda$ be an eigenvalue with a left eigenvector $y$ that satisfies \eqref{eq:sum}. Let
$Y=|y_2|+\dots+|y_n|$. Then $|y_1|=|y_2+\dots+y_n|\le Y$ and $|y_i|\le Y$ for $i\ge2$, and $Y>0$. For $k\ge2$ we have
$\lambda y_k=\sum_iy_ia_{ik}$. We take absolute values and add over $k\ge2$:
\begin{equation}\label{eq:chain}
  |\lambda|\,Y\le\sum_{i=1}^n|y_i|\,r_i\le Y\sum_{i=1}^nr_i=sY .
\end{equation}
So $|\lambda|\le s$, and $|\lambda_2(A)|\le s$.

Now let $\lambda=\lambda_2(A)$ and $|\lambda|=s$. Then equality holds in \eqref{eq:chain}, and therefore
\begin{equation}\label{eq:equal}
  |y_i|=Y\text{ for every $i$ with }r_i>0 .
\end{equation}

First suppose that $r_i=0$ for all $i\ge2$. Then the rows $2,\dots,n$ are $(1,0,\dots,0)$, and the column sums show
that the first row is $(1-s,c_2,\dots,c_n)$. This is the matrix in (a).

Now suppose that $r_j>0$ for some $j\ge2$. By \eqref{eq:equal} we have $|y_j|=Y$. So $y_j$ is the only one of the
numbers $y_2,\dots,y_n$ that is not $0$. We may assume that $y_j=1$, and then $y_1=-1$. By \eqref{eq:equal} only $r_1$
and $r_j$ can be positive. So all rows except the first and the $j$th are $(1,0,\dots,0)$, and $a_{1k}+a_{jk}=c_k$ for
all $k\ge2$. The equation $\lambda y_k=\sum_iy_ia_{ik}$ reads $0=a_{jk}-a_{1k}$ for $k\ge2$, $k\ne j$, and
$\lambda=a_{jj}-a_{1j}$ for $k=j$. So
\[
  s=|a_{jj}-a_{1j}|\le a_{jj}+a_{1j}=c_j\le s .
\]
Hence $c_j=s$, all other $c_k$ with $k\ge2$ are $0$, and one of $a_{jj}$ and $a_{1j}$ is $s$ and the other one is $0$.
As $r_j>0$, we have $a_{jj}=s$. The entries of $c$ are in decreasing order, so $j=2$ and $c_3=0$. This is the matrix
in (b).

Conversely, both matrices are in $\cS(c)$ and have rank $2$. So besides $1$ there is at most one eigenvalue that is
not $0$, and it is the trace minus $1$. The trace is $1-s$ in (a) and $1+s$ in (b).
\end{proof}

\section{The exact value in case (i)}\label{sec:exact}

In this section $n\ge3$, $c_1<n-1$ and $\sigma=c_2+\dots+c_{n-1}<1$. Again let $s=n-c_1=\sigma+c_n$. Then $s>1$, and
$c_n\le\frac{\sigma}{n-2}$ gives $s<1+\frac1{n-2}\le2$. So $1<s<2$ and $c_n=s-\sigma>0$. Let $\rho_0$ be the right
side of \eqref{eq:exact}. It is the positive root of
\begin{equation}\label{eq:f}
  f(x)=x^2-(2-s)x-(s-1)\sigma .
\end{equation}
We have $f(\sigma)=-\sigma(1-\sigma)<0$ and $f(1)=(s-1)(1-\sigma)>0$, so
\begin{equation}\label{eq:rho0}
  \sigma<\rho_0<1 .
\end{equation}
The proof of the upper bound treats real and nonreal eigenvalues in different ways. The real ones lead to the formula,
and the nonreal ones have a smaller modulus.

\begin{lemma}\label{lem:nonreal}
Let $\lambda$ be an eigenvalue of $A\in\cS(c)$ that is not real. Then $|\lambda|^2\le\frac13(1+s)$. If $n=3$, then
also $|\lambda|^2\le c_2c_3$.
\end{lemma}

\begin{proof}
Let $yA=\lambda y$ with $y\ne0$, and let $w_{ij}$ be the imaginary part of $y_i\bar y_j$. Then $w_{ij}=-w_{ji}$, and
$\sum_jw_{ij}=0$ for every $i$ by \eqref{eq:sum}. Not all $w_{ij}$ are $0$, because otherwise $y$ would be a multiple
of a real vector, and $\lambda$ would be real. From $\lambda y_k=\sum_iy_ia_{ik}$ and $\bar\lambda\bar y_l=\sum_j\bar
y_ja_{jl}$ we get
\[
  |\lambda|^2w_{kl}=\sum_{i,j}w_{ij}a_{ik}a_{jl}=\sum_{i<j}w_{ij}(a_{ik}a_{jl}-a_{jk}a_{il}) .
\]
We take absolute values and add over all pairs $k<l$. Since
\[
  \sum_{k<l}|a_{ik}a_{jl}-a_{jk}a_{il}|\le\sum_{k\ne l}a_{ik}a_{jl}=1-\sum_ka_{ik}a_{jk}\le1-a_{i1}a_{j1}=:\delta_{ij},
\]
this gives
\begin{equation}\label{eq:w}
  |\lambda|^2\sum_{i<j}|w_{ij}|\le\sum_{i<j}|w_{ij}|\,\delta_{ij} .
\end{equation}
If $w_{ij}>0$, we regard $w_{ij}$ as the size of a flow from $i$ to $j$. In every vertex the flow that goes in is
equal to the flow that goes out, because $\sum_jw_{ij}=0$. So the flow is a sum of flows along directed cycles. All
cycles have length at least $3$, because between two vertices the flow has only one direction. Hence the first
statement follows from \eqref{eq:w} if for every cycle with $m\ge3$ vertices the sum of the $\delta_{ij}$ over its
edges is at most $\frac m3(1+s)$.

Since $a_{i1}=1-r_i$, we have $\delta_{ij}=r_i+r_j-r_ir_j\le r_i+r_j$. So by \eqref{eq:r} the sum over a cycle is at
most $2s$, and $2s\le\frac43(1+s)$, because $s\le2$. This is enough if $m\ge4$. Now let $m=3$, let $1,2,3$ be the
vertices, say, and let $u_i=a_{i1}\in[0,1]$. The sum is $3-u_1u_2-u_2u_3-u_3u_1$. From $(1-u_1)(1-u_2)(1-u_3)\ge0$ we
see that
\[
  u_1u_2+u_2u_3+u_3u_1\ge u_1+u_2+u_3-1=2-(r_1+r_2+r_3)\ge2-s ,
\]
so the sum is at most $1+s$.

Finally let $n=3$. Then the eigenvalues are $1$, $\lambda$ and $\bar\lambda$, so $|\lambda|^2=\det A$. We add the
columns $2$ and $3$ to the first one. All its entries become $1$, and with $u_i=a_{i2}$ and $v_i=a_{i3}$ we get
\[
  \det A=(u_1v_2+u_2v_3+u_3v_1)-(u_2v_1+u_3v_2+u_1v_3)\le(u_1+u_2+u_3)(v_1+v_2+v_3)=c_2c_3 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
The matrix $A_0$ is stochastic, because $\sigma<1$, $c_1-n+2=2-s>0$ and $n-1-c_1=s-1>0$. Its first column has the sum
$(n-2)+(2-s)=c_1$, and the last one $1-\sigma+s-1=c_n$. So $A_0\in\cS(c)$. The bipartite graph of its positive
entries, with the rows and the columns as vertices, has no cycle, and so $A_0$ is an extreme point, see \cite[Section
3]{Kirkland}. Let $y$ be the row vector with $y_1=-1$, $y_k=c_k/\rho_0$ for $2\le k\le n-1$, and
$y_n=(1-\sigma)/(\rho_0+s-1)$. One can check with $f(\rho_0)=0$ that $yA_0=-\rho_0y$. So $\lambda_2(c)\ge\rho_0$.

Now let $A\in\cS(c)$, and let $\lambda$ be an eigenvalue of $A$ with a left eigenvector $y\ne0$ that satisfies
\eqref{eq:sum}. Let $x=|\lambda|$. We have to show that $x\le\rho_0$. As $\rho_0<1$, this implies
$|\lambda_2(A)|\le\rho_0$, as we have seen at the beginning of Section~\ref{sec:first}. By \eqref{eq:rho0} we may
assume that $x>\sigma$. Then $x>c_k$ for all $k\ge2$.

\emph{Step 1.} If $|y_k|$ with $k\ge2$ is the largest one of all $|y_i|$, then
$x|y_k|\le\sum_i|y_i|a_{ik}\le|y_k|c_k$, so $x\le c_k$, a contradiction. Hence $y_1$ is the only entry with the
largest modulus. We may assume that $y_1=-1$. Then the same estimate gives
\begin{equation}\label{eq:small}
  |y_k|\le\frac{c_k}x\qquad(k\ge2),
\end{equation}
and $y_2+\dots+y_n=1$ by \eqref{eq:sum}. For $j\ge2$ it follows that the real part of $y_j$ is at least
\[
  1-\sum_{k\ge2,\,k\ne j}|y_k|\ge1-\frac{s-c_j}x\ge1-\frac{s-c_n}x=1-\frac\sigma x=:\omega>0 .
\]

\emph{Step 2.} Let $\lambda$ be real. Then we can take $y$ real, and $y_j\ge\omega>0$ for all $j\ge2$. Suppose that
$\lambda>0$, and let $y_k$ be the largest one of $y_2,\dots,y_n$. Then
\[
  \lambda y_k=-a_{1k}+\sum_{j\ge2}y_ja_{jk}\le y_kc_k ,
\]
so $x=\lambda\le c_k$, a contradiction. So $\lambda=-x$. We add the equations $\lambda y_k=\sum_iy_ia_{ik}$ over
$k\ge2$ and get $-x=-r_1+\sum_{j\ge2}y_jr_j$. With \eqref{eq:r} and $r_1\le1$ we obtain
\[
  x=r_1-\sum_{j\ge2}y_jr_j\le r_1-\omega(s-r_1)\le1-\omega(s-1)=1-(s-1)\Bigl(1-\frac\sigma x\Bigr).
\]
After multiplication by $x$ this says that $f(x)\le0$. So $x\le\rho_0$.

\emph{Step 3.} Let $\lambda$ not be real. If $n=3$, then $x^2\le c_2c_3\le c_2^2=\sigma^2$ by Lemma~\ref{lem:nonreal},
a contradiction. Let $n\ge4$. Then $x\le z=\sqrt{(1+s)/3}$. We have $z<1$, so $z\ge z^2$, and $c_n\le\frac s3$, so
$\sigma\ge\frac23s$. Therefore
\[
  f(z)\le z^2-(2-s)z^2-\tfrac23(s-1)s=(s-1)\bigl(\tfrac13(1+s)-\tfrac23s\bigr)=-\tfrac13(s-1)^2<0 .
\]
Hence $x\le z<\rho_0$.
\end{proof}

\section{What remains open}\label{sec:open}

Theorem~\ref{thm:exact} settles the Problems 2 and 3 in case (i), and so for $n=3$. In case (ii) with $n\ge4$ we do
not know $\lambda_2(c)$, but there is a good candidate. Let $A_1$ be the matrix in $\cS(c)$ that has positive entries
only in the position $(n,n)$ and in the positions $(i,j)$ for which $i$ and $j$ are neighbors on the path
$2,1,3,4,\dots,n$. The column sums determine these entries, and in case (ii) they are positive. For $n=3$ this is the
matrix $A_0$ in \eqref{eq:A0}, and for $n=4$ it is
\[
  A_1=\begin{pmatrix}0&c_2&1-c_2&0\\1&0&0&0\\c_1-1&0&0&2-c_1\\0&0&c_2+c_3-1&2-c_2-c_3\end{pmatrix}.
\]
Since the bipartite graph of its positive entries has no cycle, $A_1$ is an extreme point of $\cS(c)$.

\begin{proposition}\label{prop:lower}
Let $n\ge3$, $0<\alpha<1$, $c_1=1+\alpha$ and $c_2=\dots=c_n=1-\frac{\alpha}{n-1}$. Then
\[
  \lambda_2(c)\ge|\lambda_2(A_1)|\ge1-2\binom{n-1}{J}^{-1}\qquad\text{with }J=\Bigl\lfloor\frac{n-1}2\Bigr\rfloor.
\]
\end{proposition}

So in case (ii) an upper bound for $\lambda_2(c)$ that depends on $c_1$ and $n$ only has to be exponentially close to
$1$, like the bound of Corollary~\ref{cor:bound}. The lower bounds in \cite[Example 4.6]{Kirkland} have a distance of
the order $1/n$ from $1$.

\begin{proof}
Let $v_0,v_1,\dots,v_{n-1}$ be the path $2,1,3,4,\dots,n$, let $u_i$ and $d_i$ be the entries of $A_1$ in the
positions $(v_i,v_{i+1})$ and $(v_{i+1},v_i)$, and let $\beta=\frac{\alpha}{n-1}$. The row sums and the column sums
give, one after the other, $u_0=1$, $d_0=1-\beta$ and
\[
  u_{2j-1}=j\beta,\quad d_{2j-1}=\alpha-(j-1)\beta,\quad u_{2j}=1-\alpha+(j-1)\beta,\quad d_{2j}=1-(j+1)\beta\qquad(j\ge1).
\]
Let $\pi$ be the stationary distribution of $A_1$. It satisfies $\pi(v_i)u_i=\pi(v_{i+1})d_i$ for all $i$. So $A_1$ is
self-adjoint for the inner product $\langle f,g\rangle=\sum_k\pi(k)f_kg_k$. Hence its eigenvalues are real, and the
smallest one is at most $\langle f,A_1f\rangle/\langle f,f\rangle$ for every $f\ne0$. We take $f$ with the values
$(-1)^i$ at $v_i$. Then $A_1f$ is equal to $-f$ except in the last position, where it is $-1+2a$ times $f$, with the
entry $a\le1$ of $A_1$ in the position $(n,n)$. So the smallest eigenvalue is at most $-1+2a\,\pi(n)\le-1+2\pi(n)$.
Finally, $\pi(1)\le1$ and
\[
  \frac{\pi(n)}{\pi(1)}=\prod_{i=1}^{n-2}\frac{u_i}{d_i}\le\prod_{j=1}^J\frac j{n-j}=\binom{n-1}J^{-1},
\]
because $u_{2j-1}/d_{2j-1}=j/(n-j)$, and $u_{2j}\le d_{2j}$ if $2j\le n-1$.
\end{proof}

\begin{question}\label{q:three}
Let $n\ge4$, $1<c_1<2$ and $c_j<1$ for $j\ge2$. Is $\lambda_2(c)=|\lambda_2(A_1)|$?
\end{question}

A positive answer would settle the Problems 2 and 3. We tested it for $243$ random vectors with $n=4$ and $203$
vectors with $n=5$. The program \file{search.cpp} lists all extreme points of $\cS(c)$, of which there are $384$ for
$n=4$ and $15000$ for $n=5$, and then it tries to increase $|\lambda_2|$ by small changes, starting from random
matrices in $\cS(c)$. In all cases $A_1$ had the largest value.

\section{Programs}\label{sec:programs}

Two programs accompany this paper, together with the file \file{columns.json}, which contains the vectors $c$ that
they use. They are written in Python, need no other packages, and run for less than a minute each.

The program \file{verify.py} works with exact fractions. For $n=3$ and $n=4$ it finds all extreme points of $\cS(c)$
from the spanning trees of the bipartite graph between rows and columns. Since every matrix in $\cS(c)$ is a convex
combination of extreme points, it can decide which products are scrambling by following the sets of positive positions
of two rows. In this way it checks the numbers $k(c)$ of Section~\ref{sec:products} for $26$ vectors. It also checks
Corollary~\ref{cor:bound}, and Theorems~\ref{thm:extremal} and~\ref{thm:exact} for all extreme points and for random
convex combinations of them, with a test of Schur and Cohn for the position of the eigenvalues.

The program \file{second\_check.py} shares no code with it. For $n\le8$ it computes the longest products that are not
scrambling from the sizes of the sets in the proof of Theorem~\ref{thm:scrambling} and multiplies the matrices. For
random vectors $c$ it tests the other statements numerically, among them Lemma~\ref{lem:nonreal} and
Theorem~\ref{thm:exact} for $n=3$ to $6$. The proofs do not use the programs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author
takes full responsibility for the contents.

\end{document}